\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\title{Two explicit 36-block pair-covering designs on 58 and 63 points}
\author{Submitting contributor: Aleksandr Gaifi}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Two explicit pair-covering designs give $C(58,11,2)\le36$ and
$C(63,12,2)\le36$. Both attain the previously published block count of Farahani \cite{version}. For each parameter set the number of pairs covered exactly once distinguishes our design from the corresponding design in that release.
We list the blocks, report the full pair-multiplicity distribution,
and provide a standalone exact verifier. These are verification examples, not new numerical bounds.
\end{abstract}
\section{Definitions and scope}
A $(v,k,2)$ covering is a family of $k$-subsets of $\{1,\ldots,v\}$
such that each pair of distinct points occurs in at least one block.
Write $C(v,k,2)$ for the smallest number of blocks. The two designs
in this note each have 36 distinct blocks. The archived catalogue \cite{ljcr} reports upper bounds of 37.
Farahani's release \cite{version} already provides 36 blocks in
both cases. This corrects the incomplete comparison in version 1.
The classical recursive counting lower bound is
$\lceil(v/k)\lceil(v-1)/(k-1)\rceil\rceil$.
For each parameter set this gives 32 (and the archived catalogue
reports a stronger lower bound of 34). Thus the present witnesses
are upper bounds, not exact values.
\section{Verification}
For a design with $b$ blocks, let $S_i$ be the set of block indices
containing point $i$. The multiplicity of the pair $\{i,j\}$ is
$|S_i\cap S_j|$. Encode $S_i$ as a $b$-bit integer.
For every pair of points the population count of the bitwise
intersection is at least one. This directly checks the covering
property and does not rely on a search heuristic.
A second verification counts pairs by iterating over each block.
Both exact procedures agree on the multiplicity histograms below.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$v$&$k$&Blocks&Distinct pairs&Prior upper bound\\
\midrule
58&11&36&1653&36\\
63&12&36&1953&36\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Design on 58 points}
Point-degree frequencies: $6:12$, $7:44$, $8:2$.

Pair-multiplicity frequencies: $1:1436$, $2:194$, $6:5$, $7:18$.

\begin{center}\footnotesize\ttfamily
\begin{tabular}{@{}l@{\quad}l@{}}
01 15 18 25 39 41 43 47 48 51 54 & 11 13 14 24 29 39 40 47 50 57 58\\
02 11 12 13 14 15 20 35 45 51 58 & 03 05 15 18 20 25 32 33 40 41 47\\
07 10 16 24 27 28 29 31 42 51 54 & 10 16 19 23 35 40 43 44 46 47 55\\
01 03 05 21 22 26 31 35 36 42 57 & 01 10 15 16 19 20 38 44 50 52 53\\
08 17 24 29 34 35 37 38 41 48 53 & 03 18 25 28 30 32 33 35 50 54 56\\
07 14 18 22 25 27 36 38 53 55 58 & 06 09 15 20 22 23 24 28 29 36 46\\
04 12 28 31 38 40 42 45 47 49 53 & 02 05 20 28 40 41 48 52 54 55 57\\
19 23 32 33 38 44 46 51 53 56 57 & 06 09 11 13 21 26 28 38 43 53 54\\
04 06 07 09 27 32 33 35 39 49 52 & 06 09 14 19 30 31 41 42 44 48 58\\
08 12 19 22 28 34 36 39 44 45 54 & 08 11 13 18 23 25 31 34 42 46 52\\
02 03 05 10 16 23 30 38 39 46 53 & 01 04 14 17 23 28 37 46 49 54 58\\
15 17 20 21 26 31 37 39 42 55 56 & 03 05 12 14 24 29 43 45 52 56 58\\
06 09 10 12 16 17 18 25 37 45 57 & 08 10 14 16 21 26 32 33 34 48 58\\
01 02 06 07 08 09 27 34 40 47 56 & 03 05 07 11 13 17 19 27 37 44 48\\
04 10 11 13 16 22 36 41 48 49 56 & 01 11 12 13 24 29 30 32 33 45 55\\
02 04 18 19 21 24 25 26 29 44 49 & 07 12 21 23 26 27 41 45 46 48 50\\
17 21 22 26 30 36 37 40 47 51 52 & 02 17 22 31 32 33 36 37 42 43 50\\
03 04 05 06 08 09 34 49 50 51 55 & 04 07 08 15 20 27 30 34 43 49 57\\
\end{tabular}\end{center}

\subsection*{Design on 63 points}
Point-degree frequencies: $6:9$, $7:54$.

Pair-multiplicity frequencies: $1:1659$, $2:265$, $3:2$, $6:8$, $7:19$.

\begin{center}\footnotesize\ttfamily
\begin{tabular}{@{}l@{\quad}l@{}}
05 12 19 20 30 31 32 34 35 45 47 54 & 03 07 08 21 25 30 39 48 51 53 55 60\\
01 03 17 18 19 29 37 49 54 57 58 59 & 01 02 04 15 20 23 42 47 48 51 56 57\\
06 09 18 19 22 24 30 42 44 56 61 62 & 01 06 13 16 24 27 31 34 52 55 57 60\\
20 22 25 27 37 39 46 47 52 59 61 63 & 04 06 07 08 18 23 24 28 32 37 45 59\\
07 08 11 17 29 31 34 41 42 46 56 63 & 02 03 06 10 11 14 15 22 24 35 41 61\\
02 12 15 18 19 25 26 31 32 34 39 50 & 10 12 14 22 28 42 50 54 55 56 60 61\\
09 11 13 16 21 26 35 37 42 53 56 59 & 13 16 17 22 29 32 36 39 45 48 51 61\\
09 11 20 32 41 44 45 47 49 55 58 60 & 02 13 15 16 28 30 33 40 46 49 58 63\\
05 11 18 19 21 27 28 41 48 51 52 53 & 04 18 19 23 33 35 36 40 46 55 60 63\\
02 07 08 09 15 21 27 36 44 52 53 54 & 04 11 13 16 23 25 33 39 40 41 54 62\\
05 06 10 14 24 25 36 39 42 49 56 58 & 01 05 07 08 22 26 33 40 49 55 57 61\\
04 10 14 17 23 26 27 29 30 52 58 60 & 01 11 12 30 36 37 38 41 43 50 57 59\\
04 21 22 23 31 34 38 43 49 53 58 61 & 02 05 15 17 29 37 38 43 55 59 60 62\\
09 10 14 31 33 34 37 40 44 48 51 59 & 07 08 10 13 14 16 18 19 20 38 43 47\\
07 08 12 27 35 48 49 50 51 52 58 62 & 03 25 27 32 33 38 40 42 43 45 52 56\\
06 12 17 20 21 24 29 33 40 47 50 53 & 01 09 17 25 28 29 35 38 39 43 44 57\\
02 03 15 20 26 28 31 34 36 45 47 62 & 06 24 26 38 41 43 44 46 48 51 54 63\\
01 10 14 21 32 45 46 50 53 57 62 63 & 03 04 05 09 12 13 16 23 44 46 50 63\\
\end{tabular}\end{center}

\section{Comparison with Farahani's examples}
Let $h_1$ count unordered point pairs occurring in exactly one block.
A bijection on points induces a bijection on pairs and preserves
their multiplicities when it maps one block family to the other.
Reordering blocks also preserves $h_1$. Direct enumeration gives
\begin{center}
\begin{tabular}{rr rr}
\toprule
$v$ & $k$ & $h_1$ (this note) & $h_1$ (Farahani v1.5.1)\\
\midrule
58 & 11 & 1436 & 1438\\
63 & 12 & 1659 & 1658\\
\bottomrule
\end{tabular}
\end{center}
Thus neither design is isomorphic to its counterpart in
\cite{version}. This comparison concerns only these two files.
It does not classify all solutions or establish historical priority.
To reproduce it, download the unmodified ZIP from \cite{version}
and run \texttt{python3 anc/compare.py PATH} from the extracted
source of this note, replacing PATH with the downloaded ZIP path.
The script checks the archive digest and both families of coverings.

\section{Weighted quotient structure}
A point can be identified by its incidence mask. Merge points
with identical masks into classes, with weight equal to the
number of original points in the class. The first design has 40
classes (22 singleton and 18 doubleton classes); the second has
44 classes (25 singleton and 19 doubleton classes).
Every original block is a union of whole classes, and its
quotient block has total weight 11 or 12, respectively.
Every two distinct classes occur together in at least one
quotient block; each class of weight two occurs in a block.
Conversely, these two conditions and the weighted block sizes
suffice to reconstruct a pair covering by expanding each class.
Indeed a pair in different classes is covered by their common
quotient block, and a pair in the same class is covered by any
block containing that class.
The file \texttt{weighted\_quotient.json} records the exact
classes and quotient blocks. This describes the structure of
these particular witnesses, not a claim that the quotient
construction is a new general method.
\section{Reproducibility and limitations}
The ancillary directory contains the two block lists in JSON,
their checksums and statistics, and a verifier requiring only
the Python standard library. Use Python 3.10 or later without optimization. Run \texttt{python3 anc/verify.py} and \texttt{python3 anc/verify\_quotient.py}
from the extracted source archive.
The constructions originated in a local computational research
project. The search and preparation of this note involved
substantial AI assistance; personal mathematical understanding
and independent human review have not been established.
The numerical certificates establish feasibility, not the
novelty, optimality, or effectiveness of a general search method.
The earlier examples establish that the numerical bounds themselves are not new. The contribution is a reproducible description and verification of these particular examples.

\end{document}